\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\appto\th@definition{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cube}[1]{\{0,1\}^{#1}}
\newcommand{\seqs}{\mathcal{I}_d}
\newcommand{\by}[1]{\overset{\raisebox{1.6pt}{\text{\tiny #1}}}}
\newcommand{\byw}[1]{\overset{\raisebox{1.6pt}{\makebox[3.1em]{\text{\tiny #1}}}}}
\hypersetup{pdftitle={An exponential bound for robust sensitivity},pdfauthor={David Turturean}}

\begin{document}

\title{An exponential bound for robust sensitivity}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
Let $f$ be a Boolean function on $\cube{n}$, let $s(x)$ be the number of coordinates of the input
$x$ whose flip changes $f(x)$, and let $S$ be a random set of coordinates drawn with probability
$\widehat f(S)^2$. Lovett, Tal and Zhang proved that
$\E\binom{\abs{S}}{d}\le a_d\,\E\,s(x)^d$ for every $d\ge1$, where $x$ is uniformly random and
$a_d$ is a constant with $a_d\le2^dd^{12d}$, and they conjectured that $a_d\le2^{O(d)}$. We prove
their conjecture: $\E\binom{\abs{S}}{d}\le 2^{-d}\binom{2d}{d}\,\E\,s(x)^d$ for every
$d\ge1$, and $2^{-d}\binom{2d}{d}\le2^d$.
\end{abstract}

\maketitle

\section*{AI disclosure}

{\setlength{\emergencystretch}{2.5em}
The theorem of this paper and its proof were obtained fully autonomously using \mbox{GPT-6.3-Astra},
and the text was written by Claude Fable~5.2. David Turturean is responsible for the paper.\par}

\linespread{1.08}\selectfont
\section{Introduction}\label{sec:intro}

Throughout, $f\colon\cube{n}\to\{-1,1\}$ is a Boolean function and the cube $\cube{n}$ carries the
uniform probability measure. For $S\subseteq[n]$ let $\chi_S(x)=(-1)^{\sum_{i\in S}x_i}$, and let
$\widehat f(S)$ denote the Fourier coefficient $\E_x[f(x)\chi_S(x)]$ of $f$ at $S$. Since
$\sum_{S}\widehat f(S)^2=\E_x f(x)^2=1$, the numbers $\widehat f(S)^2$ are the probabilities of a
random set $S\subseteq[n]$; we write $Z=\abs{S}$ for its size. For $i\in[n]$ let $e_i\in\cube{n}$
be the point whose only nonzero coordinate is the $i$th, so that $x\oplus e_i$ is $x$ with
coordinate $i$ flipped. The edge $\{x,x\oplus e_i\}$ of the cube has \emph{direction} $i$, and it is
\emph{sensitive} for $f$ if $f(x)\ne f(x\oplus e_i)$. The \emph{sensitivity} $s(x)$ of $f$ at $x$
is the number of sensitive edges at $x$.

The random variables $Z$ and $s(x)$, with $x$ uniform, have the same first moment and the same
second moment, as recalled in~\cite[Section~1]{GSTW}. Gopalan, Servedio, Tal and Wigderson
conjectured \cite[Conjecture~1.3]{GSTW} that for every $d\ge1$ the moment $\E Z^d$ is at most
$\E_x\,s(x)^d$ times a constant that depends only on $d$. They proved their conjecture for $d=3$
and $d=4$. Lovett, Tal and Zhang~\cite{LTZ} proved it for every $d$. Their main theorem
\cite[Theorem~1.4]{LTZ} is, in our notation, the inequality
\[
\E\binom{Z}{d}\;\le\;a_d\,\E_x\,s(x)^d\qquad(d\ge1)
\]
with a constant $a_d\le2^dd^{12d}$. This inequality implies the conjecture of Gopalan, Servedio,
Tal and Wigderson, because $Z^d=\sum_{k=1}^{d}k!\,S(d,k)\binom{Z}{k}$ with the Stirling numbers of
the second kind $S(d,k)\ge0$, and $s(x)^k\le s(x)^d$ for $1\le k\le d$, since $s(x)$ is a
nonnegative integer.

\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{\normalparindent}\linespread{1.08}\selectfont
Lovett, Tal and Zhang conjectured a better constant:
\begin{center}
\setlength{\fboxsep}{7pt}%
\fbox{\begin{minipage}{0.86\textwidth}
\textbf{Conjecture 6.1 of \cite{LTZ}.} ``Theorem 1.4 holds with a bound of $a_d\le2^{O(d)}$.''
\end{minipage}}
\end{center}
\end{minipage}
\vspace{5pt}

In this paper we prove Conjecture~6.1 of~\cite{LTZ}, with $a_d\le2^d$.

\begin{theorem}\label{thm:main}
For every Boolean function $f\colon\cube{n}\to\{-1,1\}$ and every integer $d\ge1$,
\begin{equation}\label{eq:main}
\E\binom{Z}{d}\;\le\;\frac{1}{2^d}\binom{2d}{d}\,\E_x\,s(x)^d\;\le\;2^d\,\E_x\,s(x)^d .
\end{equation}
\end{theorem}

Lovett, Tal and Zhang write of the improvement to $a_d\le2^{O(d)}$ that ``this will imply the
strongest quantitative form of Conjecture~1.3, and in particular imply Theorem~1.2 under the weaker
assumptions on the moments of the sensitivity'' \cite[Section~1]{LTZ}. In their numbering,
Conjecture~1.3 is the conjecture of Gopalan, Servedio, Tal and Wigderson, and Theorem~1.2 is the
bound $\sum_{\abs{S}\ge d}\widehat f(S)^2\le2^{-\Omega(d/s)}$ of the arXiv version of~\cite{GSTW}
for functions with $s(x)\le s$ at every input~$x$; the weaker assumptions replace $s(x)\le s$ by
$\E_x\,s(x)^d\le s^d$.

For $d=1$ the first inequality of \eqref{eq:main} is an equality. For $d=2$ the constant
$\tfrac32$ is larger than necessary, because the equalities of the first and second moments give
$\E\binom{Z}{2}=\tfrac12\,\E_x[s(x)(s(x)-1)]\le\tfrac12\,\E_x\,s(x)^2$.

The proof of Theorem~\ref{thm:main} works on the subcubes of dimension $d$. For the restriction
of $f$ to such a subcube, the Fourier coefficient at the full set of coordinates is bounded by the
number of closed walks in the subcube that run along sensitive edges and use every direction
exactly twice (Proposition~\ref{prop:face}); the proof uses a signed adjacency matrix of the kind
that Huang~\cite{Huang} used to prove the sensitivity conjecture. Averaging over the subcubes
bounds $d!\,\E\binom{Z}{d}$ by $2^{-n}$ times the number of closed walks of length $2d$ along
sensitive edges of $f$ (Proposition~\ref{prop:average}). The noncommutative Khintchine inequality,
with the constant of Buchholz~\cite{Buchholz}, bounds $2^{-n}$ times this number of walks by
$(2d-1)!!\;\E_x\,s(x)^d$ (Proposition~\ref{prop:walks}).

\section{Closed walks on the sensitive edges of a cube}\label{sec:face}

For a square matrix $X$ of order $N$ we write $\tr X=\frac1N\sum_{v}X_{vv}$ for its normalized
trace, so that $\tr I=1$.

Fix $d\ge1$. The vertices $u\in\cube{d}$ index the standard basis $(\delta_u)$ of $\R^{2^d}$. We write
$\abs{u}$ for the sum $u_1+\dots+u_d$. For $i\in[d]$ let $\gamma_i$ be the matrix of order $2^d$ with
\begin{equation}\label{eq:gamma}
\gamma_i\,\delta_u=(-1)^{u_1+\dots+u_{i-1}}\,\delta_{u\oplus e_i}\qquad(u\in\cube{d}).
\end{equation}

\begin{lemma}\label{lem:clifford}
For every $i\in[d]$ we have $\gamma_i^2=I$, and $\gamma_i\gamma_k=-\gamma_k\gamma_i$ for $i\ne k$.
Consequently, for all real numbers $z_1,\dots,z_d$,
\begin{equation}\label{eq:square}
\Bigl(\sum_{i=1}^d z_i\gamma_i\Bigr)^{2}=\Bigl(\sum_{i=1}^d z_i^2\Bigr)I .
\end{equation}
\end{lemma}

\begin{proof}
The sign in \eqref{eq:gamma} depends only on the coordinates before $i$, and the flip of
coordinate $i$ does not change them. Hence
$\gamma_i^2\,\delta_u=(-1)^{2(u_1+\dots+u_{i-1})}\,\delta_u=\delta_u$.

Let $i<k$. The flip of coordinate $k$ does not change the sign in \eqref{eq:gamma} for $\gamma_i$.
The flip of coordinate $i$ changes $u_1+\dots+u_{k-1}$ by $\pm1$ and so reverses the sign in
\eqref{eq:gamma} for $\gamma_k$:
\begin{align*}
\gamma_i\gamma_k\,\delta_u&=(-1)^{u_1+\dots+u_{k-1}}\,(-1)^{u_1+\dots+u_{i-1}}\;\delta_{u\oplus e_i\oplus e_k},\\
\gamma_k\gamma_i\,\delta_u&=-(-1)^{u_1+\dots+u_{i-1}}\,(-1)^{u_1+\dots+u_{k-1}}\;\delta_{u\oplus e_i\oplus e_k}.
\end{align*}
Therefore $\gamma_i\gamma_k=-\gamma_k\gamma_i$ for $i<k$, and the case $i>k$ is the same identity
with the roles of $i$ and $k$ exchanged. In the expansion of the square in \eqref{eq:square}, the
terms $z_iz_k(\gamma_i\gamma_k+\gamma_k\gamma_i)$ with $i<k$ vanish and the terms $z_i^2\gamma_i^2$
add up to the right-hand side.
\end{proof}

If coordinate $i$ is the one added at step $d+1-i$ of the recursion in \cite[Lemma~2.2]{Huang},
then $\sum_i\gamma_i$ is the signed adjacency matrix of the cube that Huang constructs there, whose
square is $dI$. Mathews~\cite{Mathews} identifies Huang's matrix with multiplication by the sum of
the generators of a Clifford algebra. The matrices $\gamma_i$ satisfy the relations of these
generators.

For the rest of this section fix a function $g\colon\cube{d}\to\{-1,1\}$. As for $f$, an edge
$\{u,u\oplus e_i\}$ of $\cube{d}$ is \emph{sensitive} for $g$ if $g(u)\ne g(u\oplus e_i)$, and it is
\emph{insensitive} otherwise. For real numbers $z_1,\dots,z_d$ put
\[
q=\sum_{i=1}^d z_i^2,\qquad A=\sum_{i=1}^d z_i\gamma_i,\qquad
G=\diag\bigl(g(u)\bigr),\qquad P=\diag\bigl((-1)^{\abs{u}}\bigr),\qquad \Gamma=GP,
\]
\[
B=\tfrac12\,(A-GAG),\qquad C=\tfrac12\,(A+GAG).
\]
The matrix $\Gamma$ is diagonal with entries $\Gamma_{uu}=g(u)(-1)^{\abs{u}}$, and the Fourier
coefficient of $g$ at the full set $[d]$ is
$\widehat g([d])=2^{-d}\sum_{u}g(u)(-1)^{\abs{u}}=\tr\Gamma$.

\begin{lemma}\label{lem:trace}
Let $g\colon\cube{d}\to\{-1,1\}$, and let $q$, $\Gamma$ and $B$ be as above. For all real numbers
$z_1,\dots,z_d$,
\begin{equation}\label{eq:trace}
\tr\bigl(\Gamma B^{2d}\bigr)=q^{d}\;\widehat g([d]).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: $B$ and $C$ are the sensitive and the insensitive part of $A$.} The entry of $GAG$
at $(v,u)$ is $g(v)g(u)A_{vu}$, and $A_{vu}\ne0$ only if $\{u,v\}$ is an edge of the cube. On a
sensitive edge $g(v)g(u)=-1$, and on an insensitive edge $g(v)g(u)=1$. Hence $B$ agrees with $A$ on
the sensitive edges and vanishes elsewhere, $C$ agrees with $A$ on the insensitive edges and
vanishes elsewhere, and
\[
A=B+C,\qquad GAG=C-B .
\]

\emph{Step 2: $B^2+C^2=qI$.} By \eqref{eq:square}, $A^2=qI$. Since $G^2=I$, also
$(GAG)^2=GA^2G=qI$. Therefore
\begin{align*}
qI&=(B+C)^2=B^2+C^2+(BC+CB),\\
qI&=(C-B)^2=B^2+C^2-(BC+CB),
\end{align*}
and the sum of the two lines is $2qI=2(B^2+C^2)$.

\emph{Step 3: $\Gamma C=-C\Gamma$.} Let $C_{vu}\ne0$. By Step~1, $v=u\oplus e_i$ for some $i$ and
$g(v)=g(u)$. Since $\abs{v}=\abs{u}\pm1$, the diagonal entries of $\Gamma$ at $v$ and at $u$ are
opposite:
\[
\Gamma_{vv}=g(v)(-1)^{\abs{v}}=-g(u)(-1)^{\abs{u}}=-\Gamma_{uu}.
\]
Hence
\[
(\Gamma C)_{vu}=\Gamma_{vv}C_{vu}=-C_{vu}\Gamma_{uu}=-(C\Gamma)_{vu},
\]
and both sides vanish if $C_{vu}=0$.

\emph{Step 4: $\tr(\Gamma C^{2j})=0$ for every $j\ge1$.} We have
\[
\tr\bigl(\Gamma C^{2j}\bigr)=\tr\bigl((\Gamma C)\,C^{2j-1}\bigr)
\by{Step 3}{=}-\tr\bigl(C\,\Gamma\,C^{2j-1}\bigr)
\by{cyclicity}{=}-\tr\bigl(\Gamma\,C^{2j-1}C\bigr)=-\tr\bigl(\Gamma C^{2j}\bigr),
\]
so $\tr(\Gamma C^{2j})=0$.

\emph{Step 5: conclusion.} By Step~2, $B^2=qI-C^2$, and the binomial formula gives
\[
B^{2d}=(qI-C^2)^d=q^dI+\sum_{j=1}^{d}\binom{d}{j}(-1)^j\,q^{d-j}\,C^{2j}.
\]
Multiplying by $\Gamma$ and taking the trace, every term with $j\ge1$ vanishes by Step~4, and
$\tr(\Gamma B^{2d})=q^d\,\tr\Gamma=q^d\,\widehat g([d])$.
\end{proof}

\begin{definition}\label{def:walk}
Let $\seqs$ be the set of sequences $(i_1,\dots,i_{2d})\in[d]^{2d}$ in which every direction
$i\in[d]$ occurs exactly twice. A \emph{twofold walk} of $g$ is a pair $(u;i_1,\dots,i_{2d})$ of a
vertex $u\in\cube{d}$ and a sequence $(i_1,\dots,i_{2d})\in\seqs$ such that every step of the walk
\[
u=u^{0},\,u^{1},\,\dots,\,u^{2d},\qquad u^{t}=u^{t-1}\oplus e_{i_t},
\]
runs along a sensitive edge of $g$. Every coordinate is flipped twice, so $u^{2d}=u$ and the walk is
closed. We write $W(g)$ for the number of twofold walks of $g$.
\end{definition}

\begin{proposition}\label{prop:face}
For every $g\colon\cube{d}\to\{-1,1\}$,
\begin{equation}\label{eq:face}
d!\;\bigl\lvert\widehat g([d])\bigr\rvert\;\le\;2^{-d}\,W(g).
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:trace}, the identity \eqref{eq:trace} holds for all real numbers
$z_1,\dots,z_d$, and its two sides are polynomials in $z_1,\dots,z_d$. Hence the coefficients of the
monomial $z_1^2z_2^2\cdots z_d^2$ on the two sides are equal.

\emph{Step 1: the right-hand side.} In the product $q^d=(z_1^2+\dots+z_d^2)^d$ the monomial
$z_1^2\cdots z_d^2$ arises once for each way of taking a different term $z_i^2$ from each of the
$d$ factors, that is $d!$ times. Its coefficient in $q^d\,\widehat g([d])$ is therefore
$d!\,\widehat g([d])$.

\emph{Step 2: the left-hand side.} Let $B_i$ be the matrix that agrees with $\gamma_i$ on the
sensitive edges in direction $i$ and vanishes elsewhere. By Step~1 of the proof of
Lemma~\ref{lem:trace}, $B=\sum_i z_iB_i$, and therefore
\[
\tr\bigl(\Gamma B^{2d}\bigr)=\sum_{(i_1,\dots,i_{2d})\in[d]^{2d}}z_{i_1}z_{i_2}\cdots z_{i_{2d}}\;
\tr\bigl(\Gamma\,B_{i_{2d}}\cdots B_{i_2}B_{i_1}\bigr).
\]
The coefficient of $z_1^2\cdots z_d^2$ is the sum of $\tr(\Gamma B_{i_{2d}}\cdots B_{i_1})$ over
the sequences $(i_1,\dots,i_{2d})\in\seqs$.

\emph{Step 3: each trace counts walks with signs.} By \eqref{eq:gamma},
$B_i\delta_u=\pm\delta_{u\oplus e_i}$ if the edge $\{u,u\oplus e_i\}$ is sensitive, and
$B_i\delta_u=0$ otherwise. Hence, for $(i_1,\dots,i_{2d})\in\seqs$,
\[
B_{i_{2d}}\cdots B_{i_2}B_{i_1}\,\delta_u=
\begin{cases}\pm\delta_u&\text{if $(u;i_1,\dots,i_{2d})$ is a twofold walk of $g$,}\\
0&\text{otherwise.}\end{cases}
\]
The diagonal entries of $\Gamma$ are $\pm1$, so
$\abs{\tr(\Gamma B_{i_{2d}}\cdots B_{i_1})}$ is at most $2^{-d}$ times the number of vertices $u$
for which $(u;i_1,\dots,i_{2d})$ is a twofold walk. Summing over $\seqs$ and using Steps~1
and~2,
\[
d!\;\bigl\lvert\widehat g([d])\bigr\rvert
=\Bigl\lvert\sum_{(i_1,\dots,i_{2d})\in\seqs}\tr\bigl(\Gamma B_{i_{2d}}\cdots B_{i_1}\bigr)\Bigr\rvert
\le 2^{-d}\,W(g).\qedhere
\]
\end{proof}

\section{Averaging over the subcubes}\label{sec:average}

Let $f\colon\cube{n}\to\{-1,1\}$ be as in Section~\ref{sec:intro}. The \emph{sensitivity graph} of
$f$~\cite{GSTW} has vertex set $\cube{n}$, and its edges are the sensitive edges of $f$. The degree
of $x$ in this graph is $s(x)$. Let $M$ be the adjacency matrix of the sensitivity graph, a symmetric
matrix of order $2^n$ with entries $0$ and $1$.

For a set $U\subseteq[n]$ with $\abs{U}=d$ and a point $y\in\cube{[n]\setminus U}$, let
$f_{U,y}\colon\cube{U}\to\{-1,1\}$ be the restriction $f_{U,y}(u)=f(u,y)$, where $(u,y)$ is the point
of $\cube{n}$ with coordinates $u$ on $U$ and $y$ outside $U$. We identify $\cube{U}$ with $\cube{d}$
through the increasing bijection $U\to[d]$, so that Section~\ref{sec:face} applies to $f_{U,y}$.

\begin{lemma}\label{lem:restrict}
For every $U\subseteq[n]$ of size $d$, with $y$ uniform in $\cube{[n]\setminus U}$,
\begin{equation}\label{eq:restrict}
\E_y\,\widehat{f_{U,y}}(U)^2=\sum_{S\supseteq U}\widehat f(S)^2 .
\end{equation}
\end{lemma}

\begin{proof}
For $S\subseteq[n]$ we have $\chi_S(u,y)=\chi_{S\cap U}(u)\,\chi_{S\setminus U}(y)$. Inserting
the Fourier expansion of $f$, the sum of $\widehat f(S)\chi_S$ over $S\subseteq[n]$, we obtain for
fixed $y$
\[
\widehat{f_{U,y}}(U)=\E_u\bigl[f(u,y)\chi_U(u)\bigr]
=\sum_{T\subseteq[n]\setminus U}\widehat f(U\cup T)\,\chi_T(y),
\]
because $\E_u[\chi_{S\cap U}(u)\chi_U(u)]$ is $1$ if $S\supseteq U$ and $0$ otherwise. The right-hand
side is the Fourier expansion of the function $y\mapsto\widehat{f_{U,y}}(U)$ on
$\cube{[n]\setminus U}$, and Parseval's identity gives
$\E_y\,\widehat{f_{U,y}}(U)^2=\sum_{T}\widehat f(U\cup T)^2$.
\end{proof}

Restrictions to subcubes are also the starting point of \cite{GSTW} and~\cite{LTZ}. By Lemma~3.2
of~\cite{LTZ}, $\E\binom{Z}{d}$ and $2^{-n}$ times the number of subcubes of dimension $d$ on which
the restriction of $f$ has degree $d$ differ by a factor of at most $2^d$.

\begin{proposition}\label{prop:average}
Let $M$ be the adjacency matrix of the sensitivity graph of $f$. For every integer $d\ge1$,
\begin{equation}\label{eq:average}
d!\;\E\binom{Z}{d}\;\le\;\tr\bigl(M^{2d}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: the binomial moment as a sum over subcubes.} A set $S$ contains $\binom{\abs{S}}{d}$
subsets $U$ of size $d$. Hence
\[
\E\binom{Z}{d}=\sum_{S}\widehat f(S)^2\binom{\abs{S}}{d}
=\sum_{\abs{U}=d}\;\sum_{S\supseteq U}\widehat f(S)^2
\by{\eqref{eq:restrict}}{=}\sum_{\abs{U}=d}\E_y\,\widehat{f_{U,y}}(U)^2 .
\]

\emph{Step 2: Proposition~\ref{prop:face} on each subcube.} Since
$\abs{\widehat{f_{U,y}}(U)}\le1$, the square of this coefficient is at most its absolute value. By
\eqref{eq:face} applied to $g=f_{U,y}$,
\[
d!\;\widehat{f_{U,y}}(U)^2\;\le\;d!\;\bigl\lvert\widehat{f_{U,y}}(U)\bigr\rvert\;\le\;2^{-d}\,W(f_{U,y}).
\]
The expectation over $y$ is an average over $2^{n-d}$ points. With Step~1,
\begin{equation}\label{eq:sumW}
d!\;\E\binom{Z}{d}\;\le\;\sum_{\abs{U}=d}2^{-(n-d)}\sum_{y}2^{-d}\,W(f_{U,y})
=2^{-n}\sum_{\abs{U}=d}\;\sum_{y}W(f_{U,y}).
\end{equation}

\emph{Step 3: every twofold walk is a closed walk in the sensitivity graph.} The edge
$\{u,u\oplus e_i\}$ is sensitive for $f_{U,y}$ exactly when the edge
$\{(u,y),(u\oplus e_i,y)\}$ is sensitive for $f$. Let $(u;i_1,\dots,i_{2d})$ be a twofold walk of
$f_{U,y}$, and let $j_t\in U$ be the element that the increasing bijection $U\to[d]$ sends to
$i_t$. The walk that starts at $x=(u,y)$ and flips the coordinates $j_1,\dots,j_{2d}$ in this
order is then a closed walk of length $2d$ in the sensitivity graph of $f$, and every element of
$U$ occurs exactly twice among $j_1,\dots,j_{2d}$. This closed walk, with its starting point
marked, determines the set $U$ of its directions, then the points $y$ and $u$, which are the
coordinates of its starting point outside and inside $U$, and then the sequence
$(i_1,\dots,i_{2d})$. Different triples of a set $U$, a point $y$ and a twofold walk of $f_{U,y}$
therefore give different closed walks with a marked starting point, and
\[
\sum_{\abs{U}=d}\;\sum_{y}W(f_{U,y})\;\le\;\sum_{x\in\cube{n}}\bigl(M^{2d}\bigr)_{xx}=2^{n}\,\tr\bigl(M^{2d}\bigr),
\]
because $(M^{2d})_{xx}$ is the number of closed walks of length $2d$ in the sensitivity graph that
start at $x$. Together with \eqref{eq:sumW} this proves \eqref{eq:average}.
\end{proof}

\section{The number of closed walks in the sensitivity graph}\label{sec:walks}

To bound $\tr(M^{2d})$ from above we use the noncommutative Khintchine inequality with the constant
$(2d-1)!!$ of Buchholz, in the following case, restated in our notation.

\begin{theorem}[Buchholz {\cite[Theorem~5]{Buchholz}}]\label{thm:buchholz}
Let $H_1,\dots,H_m$ be real symmetric matrices of the same order, and let
$\eps_1,\dots,\eps_m$ be independent random signs, each uniform on $\{-1,1\}$. For every integer
$d\ge1$,
\[
\E_\eps\,\tr\Bigl[\Bigl(\sum_{i=1}^m\eps_iH_i\Bigr)^{2d}\Bigr]\;\le\;(2d-1)!!\;
\tr\Bigl[\Bigl(\sum_{i=1}^m H_i^2\Bigr)^{d}\Bigr].
\]
\end{theorem}

Theorem~5 of~\cite{Buchholz} is stated for operators $A_1,\dots,A_m$ in the noncommutative
$L_{2d}$ space of a semifinite von Neumann algebra with a trace, and for the Rademacher functions
$r_1,\dots,r_m$ on $[0,1]$. In our letters it reads
\[
\Bigl\lVert\sum_{i=1}^mA_i\otimes r_i\Bigr\rVert_{2d}\;\le\;\bigl((2d-1)!!\bigr)^{1/2d}\,
\max\Bigl\{\Bigl\lVert\Bigl(\sum_{i=1}^mA_i^*A_i\Bigr)^{1/2}\Bigr\rVert_{2d},\;
\Bigl\lVert\Bigl(\sum_{i=1}^mA_iA_i^*\Bigr)^{1/2}\Bigr\rVert_{2d}\Bigr\}.
\]
Theorem~\ref{thm:buchholz} is the case of the algebra of matrices of a fixed order with the trace
$\tr$ and of $A_i=H_i$. The Rademacher functions are independent uniform signs, and by
\cite[equation~(5)]{Buchholz} the $2d$th power of the left-hand side is
$\E_\eps\tr[(\sum_i\eps_iH_i)^{2d}]$. Since $H_i^*H_i=H_iH_i^*=H_i^2$, the two terms of the maximum
are equal, and the $2d$th power of each is $\tr[(\sum_iH_i^2)^d]$.

For $i\in[n]$ let $M_i$ be the adjacency matrix of the sensitive edges of $f$ in direction $i$, so
that $M=\sum_{i=1}^nM_i$.

\begin{proposition}\label{prop:walks}
Let $M$ be the adjacency matrix of the sensitivity graph of $f$. For every integer $d\ge1$,
\begin{equation}\label{eq:walks}
\tr\bigl(M^{2d}\bigr)\;\le\;(2d-1)!!\;\E_x\,s(x)^d .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: signs on the directions do not change the trace.} For
$\eps\in\{-1,1\}^n$ let $R_\eps$ be the diagonal matrix with entry $\prod_{i}\eps_i^{x_i}$ at
$x\in\cube{n}$. Then $R_\eps^2=I$. A nonzero entry of $M_i$ sits at a pair $(x\oplus e_i,x)$, and
the diagonal entries of $R_\eps$ at $x\oplus e_i$ and at $x$ differ by the factor $\eps_i$. Hence
$R_\eps M_iR_\eps=\eps_iM_i$ for every $i$, and $R_\eps MR_\eps=\sum_i\eps_iM_i$. Since
$R_\eps^2=I$, we have $(R_\eps MR_\eps)^{2d}=R_\eps M^{2d}R_\eps$ and
$\tr(R_\eps M^{2d}R_\eps)=\tr(M^{2d}R_\eps^2)=\tr(M^{2d})$. Therefore
\[
\tr\bigl(M^{2d}\bigr)=\tr\Bigl[\Bigl(\sum_{i=1}^n\eps_iM_i\Bigr)^{2d}\Bigr]
\qquad\text{for every }\eps\in\{-1,1\}^n .
\]

\emph{Step 2: $\sum_iM_i^2=\diag(s(x))$.} The sensitive edges in direction $i$ are pairwise
disjoint. Hence $M_i^2$ is the diagonal matrix whose entry at $x$ is $1$ if the edge
$\{x,x\oplus e_i\}$ is sensitive and $0$ otherwise, and the entry of $\sum_iM_i^2$ at $x$ is the
number $s(x)$ of sensitive edges at $x$.

\emph{Step 3: the Khintchine inequality.} We average the identity of Step~1 over independent uniform
signs and apply Theorem~\ref{thm:buchholz} with $m=n$ to the symmetric matrices $H_i=M_i$:
\begin{align*}
\tr\bigl(M^{2d}\bigr)&\byw{Step 1}{=}\E_\eps\,\tr\Bigl[\Bigl(\sum_{i=1}^n\eps_iM_i\Bigr)^{2d}\Bigr]\\
&\byw{Thm.~\ref{thm:buchholz}}{\le}(2d-1)!!\;\tr\Bigl[\Bigl(\sum_{i=1}^nM_i^2\Bigr)^{d}\Bigr]
\by{Step 2}{=}(2d-1)!!\;\tr\,\diag\bigl(s(x)^d\bigr),
\end{align*}
and $\tr\,\diag(s(x)^d)=2^{-n}\sum_xs(x)^d=\E_x\,s(x)^d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have
\[
d!\;\E\binom{Z}{d}\by{\eqref{eq:average}}{\le}\tr\bigl(M^{2d}\bigr)
\by{\eqref{eq:walks}}{\le}(2d-1)!!\;\E_x\,s(x)^d .
\]
Dividing by $d!$ gives the first inequality of \eqref{eq:main}, because
$(2d)!=(2d-1)!!\cdot2^d\,d!$ and therefore
\[
\frac{(2d-1)!!}{d!}=\frac{(2d)!}{2^d\,d!\,d!}=\frac{1}{2^d}\binom{2d}{d}.
\]
The second inequality of \eqref{eq:main} holds because
$\binom{2d}{d}\le\sum_{k=0}^{2d}\binom{2d}{k}=4^d$.
\end{proof}

\end{document}